\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={Dynamic-Programming Streaming Schedules, Binary GGM Copath Minimality, and VOLE Polynomial-Hash Soundness for Embedded FAEST' (Potluck) and MPC-in-the-Head},
  pdfauthor={Jacob Sussman},
  pdfsubject={Post-quantum cryptography, MPC-in-the-Head, VOLE-in-the-Head, FAEST, dynamic programming, GGM seed trees, Lean 4 formalization}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\GF}{\mathrm{GF}}
\newcommand{\FAESTp}{\texttt{FAEST}$'$}
\newcommand{\FAEST}{\texttt{FAEST}}
\newcommand{\MQOM}{\texttt{MQOM}}
\newcommand{\SDitH}{\texttt{SDitH}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\nullity}{nullity}

\title[Streaming DP Schedules, GGM Copath Minimality, and VOLE Soundness]
  {Dynamic-Programming Streaming Schedules, Binary GGM Copath Minimality, and VOLE Polynomial-Hash Soundness for Embedded \texttt{FAEST}$'$ (Potluck) and MPC-in-the-Head}
\author{Jacob Sussman}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
Offline/online presignature reorderings such as \texttt{FAEST}$'$ (Potluck) reduce wide-area threshold signing latency for \texttt{FAEST}-EM-128f from $5.2\,\mathrm{s}$ to $0.10\,\mathrm{s}$ ($52\times$) and cut online traffic from $13.0\,\mathrm{MB}$ to $1{,}840\,\mathrm{B}$ ($>7{,}000\times$) while preserving the $4{,}170\,\mathrm{B}$ signature format. In the cited threshold Potluck evaluation, the approximately $150\,\mathrm{KB}$ plain presignature representation is assigned to the coordinator while each distributed signer retains much smaller state (roughly $100\,\mathrm{B}$ of durable state, or a $12\,\mathrm{KB}$ compact node-sketch). In a hypothetical standalone or coordinator-colocated embedded deployment on an SRAM-constrained microcontroller such as a $128\,\mathrm{KB}$ ARM Cortex-M4, however, retaining that full $150\,\mathrm{KB}$ presignature representation locally would exceed on-chip memory, and stateful presignature storage motivates formal analysis of streaming schedules, verification soundness, and mask-reuse models. We establish and machine-verify four core algorithmic and cryptographic theorems addressing these memory-scheduling, soundness, and seed-tree constraints. First, for an $m$-stage streaming pipeline with additive checkpoint sizes $\mathrm{sz}(i)$ and recomputation costs $\mathrm{rc}(i)$ under a hard SRAM cap $B$, we prove exact global optimality of the Bellman $0/1$ dynamic program over all $2^m$ checkpoint subsets. Second, for any non-negative interval demand function $w(i,j)$ ($0\le i<j\le m$), we prove exact primal--dual minimax optimality of the $O(m^2)$ prefix-potential dynamic program $P(j)=\max_{0\le i<j}(P(i)+w(i,j))$ together with an explicit disjoint-interval dual certificate, while carefully scoping this interval-constraint optimum against unrestricted whole-transcript encoding and Sylvester nullity subadditivity. Third, over any field $K$, we prove completeness and a root-count bound for VOLE polynomial-hash aggregation---showing that any corrupted coordinate passes for at most $N-1$ challenges in any finite challenge set $S\subseteq K$, which yields false-acceptance probability at most $(N-1)/|S|$ under the additional model assumption that the verifier's challenge $\chi$ is sampled uniformly from $S$ independently of the committed vectors $(u,v,q)$---together with exact linear key extraction $k=(z_1-z_2)/(c_1-c_2)$ under the idealized affine-response reuse model $z_j = r + c_j k$ ($c_1\ne c_2$) with an unchanged mask $r$. Fourth, in a formal depth-$d$ binary Goldreich--Goldwasser--Micali (GGM) seed tree over $\{0,1\}^d$, we prove exact unique copath coverage of all $2^d-1$ non-target leaves and the exact information-theoretic lower bound $|C|\ge d$ for every valid punctured-opening subtree cover $C$. All four universal theorems are formally verified in Lean~4 (\texttt{v4.37.1}, Mathlib \texttt{58f6e1ab}) across four modular proof files and independently replayed via \texttt{leanchecker --verbose --fresh}. Companion finite-field codec benchmarks, illustrative analytical SRAM component budgets for the assumed standalone/coordinator-colocated deployment (explicitly distinguished from both documented \texttt{FAEST}$'$ implementation requirements and compiled microcontroller RAM measurements), and deterministic Python fault-injection simulations under idealized reuse/perturbation models (explicitly distinguished from demonstrated behavior of an actual signing implementation under physical faults) are provided as reproducible audits outside the Lean kernel.
\end{abstract}

\maketitle

\section{Introduction and Embedded Constraint Landscape}
\label{sec:intro}

Post-quantum signature schemes built from the MPC-in-the-Head (MPCitH) and VOLE-in-the-Head paradigms---notably \FAEST~\cite{FAEST2023}, \MQOM~\cite{MQOM}, and \SDitH~\cite{SDitH} in Round~2 of the NIST additional post-quantum signature standardization process---derive security from symmetric primitives (AES, block ciphers, or syndrome decoding) rather than structured lattices. Their primary operational obstacle in distributed and embedded settings is prover interaction and working-memory footprint. In a direct $2$-of-$3$ threshold execution of \FAEST-EM-128f over a wide-area network (WAN), binding the message $m$ into the initialization vector ($\mathrm{IV}$) and first Fiat--Shamir challenge forces the entire $200$-round, $13.0\,\mathrm{MB}$ MPC computation into the online signing phase, incurring roughly $5.2\,\mathrm{s}$ of WAN latency ($77\,\mathrm{ms}$ over a LAN)~\cite{CN000006}.

The \FAESTp{} (Potluck) architecture analyzed in~\cite{CN000006} removes this online bottleneck by reordering the Fiat--Shamir transcript so that the message $m$ enters only in the final online challenge ($\mathrm{Ch}_3$). Steps~1--3---GGM seed-tree expansion, VOLE correlation generation, and AES witness commitment---execute offline to produce a single-use presignature, leaving only two online round trips and $1{,}840\,\mathrm{B}$ of pre-framing traffic. Online WAN latency drops from $5.2\,\mathrm{s}$ to $0.10\,\mathrm{s}$ (a $52\times$ reduction; $4\,\mathrm{ms}$ on a LAN, $19.25\times$), online communication drops by $7{,}065\times$ ($>7{,}000\times$), and the emitted \FAEST-EM-128f signature remains unchanged at $4{,}170\,\mathrm{B}$. Analogous offline/online profiles appear across threshold MPCitH candidates: for $2$-of-$3$ \MQOM-fast~\cite{CN000008}, $137$ offline rounds and $10.5\,\mathrm{MB}$ ($3.5\,\mathrm{s}$ WAN) similarly collapse to $0.10\,\mathrm{s}$ online latency with $6.3\,\mathrm{KB}$ compact state.

Deploying \FAESTp{} in constrained $32$-bit embedded environments---specifically under the \emph{hypothetical standalone (single-device) or coordinator-colocated microcontroller deployment} assumed in our memory analysis (such as an STM32F407 ARM Cortex-M4 with $128\,\mathrm{KB}=131{,}072\,\mathrm{B}$ of internal SRAM holding the full presignature locally, rather than the distributed signer role of~\cite{CN000006})---exposes three coupled mathematical and systems constraints:
\begin{enumerate}
  \item \emph{SRAM capacity vs.\ recomputation for locally held presignatures.} In the threshold evaluation of~\cite{CN000006}, the plain $150\,\mathrm{KB}=153{,}600\,\mathrm{B}$ presignature representation is assigned to the \emph{coordinator}, whereas each distributed threshold \emph{signer} retains much smaller state ($\sim 100\,\mathrm{B}$ of durable signer state, with a $12\,\mathrm{KB}$ compact node-sketch representation). Under our assumed standalone or coordinator-colocated embedded deployment where a single $128\,\mathrm{KB}$ Cortex-M4 holds the full $150\,\mathrm{KB}$ presignature representation locally, on-chip SRAM is exceeded by $22\,\mathrm{KB}$. Embedded implementations that checkpoint intermediate streaming state or enforce cross-round verification constraints in such a deployment need exact optimization algorithms with clear modeling boundaries; we distinguish our illustrative component budgets in Section~\ref{sec:dp-eval} from documented \FAESTp{} implementation requirements.
  \item \emph{VOLE verification soundness and stateful presignature-reuse models.} Compressing multi-coordinate VOLE correlations into a compact check relies on polynomial-hash root-count soundness over a field $K$ together with the additional model assumption that the verifier's challenge $\chi\in S$ is drawn uniformly at random independently of the committed vectors. Simultaneously, moving Steps~1--3 offline converts a stateless signing algorithm into a stateful presignature consumer. Under an idealized affine-response model $z = r + ck$ (or an idealized seed-tree reuse model), reusing a fixed mask $r$ across distinct challenges---or an idealized fault perturbation that freezes the RNG/salt or flips a single challenge bit while the presignature mask remains fixed---mathematically yields linear or double-opening key recovery. We emphasize that these are conditional algebraic results and software simulations rather than demonstrated physical fault behavior of a compiled signing implementation.
  \item \emph{Exact binary GGM punctured-opening minimality and depth barrier.} Both the offline round complexity of \FAESTp{} and the compact opening size of MPCitH signatures stem from the binary Goldreich--Goldwasser--Micali (GGM) seed tree~\cite{GGM1986}. Understanding both why $d$ copath seeds are information-theoretically unimprovable for punctured openings and why depth $\log_2 N$ resists black-box parallel compression~\cite{CN000135} ties the latency, SRAM, and fault phenomena into a unified architectural picture.
\end{enumerate}

\subsection*{Contributions and Verification Boundary}
This paper establishes four core mathematical results---each formally proved in Lean~4~\cite{Repo}---paired with clearly delimited analytical budget models and deterministic Python audits:
\begin{itemize}
  \item \emph{Exact dynamic-programming streaming schedules (Section~\ref{sec:dp}).} We prove two universal optimization theorems: (i) exact global optimality of the Bellman $0/1$ checkpointing DP (\texttt{dpMinRecomp}) over all $2^m$ checkpoint subsets subject to a hard SRAM cap $B$ (Theorem~\ref{thm:checkpoint-dp}), and (ii) exact primal--dual minimax optimality of the $O(m^2)$ interval-demand prefix-potential DP (\texttt{intervalDP}) with an explicit disjoint-interval dual chain certificate for arbitrary non-negative interval demands $w(i,j)$ (Theorem~\ref{thm:interval-dp}). Remark~\ref{rem:dp-scope} explicitly distinguishes interval-constrained allocation optimality from unrestricted whole-transcript encoding and notes Sylvester's nullity subadditivity for linear chains. Section~\ref{sec:dp-eval} presents finite-field adapted-basis codec audits alongside an illustrative six-component analytical $128\,\mathrm{KB}$ SRAM working-set model for a hypothetical standalone or coordinator-colocated microcontroller deployment, explicitly distinguishing these illustrative synthetic component budgets (and the proportional $25/60$ scaling of $150\,\mathrm{KB}$ to $64{,}000\,\mathrm{B}$) from both documented \FAESTp{} implementation requirements and compiled microcontroller binary RAM measurements.
  \item \emph{VOLE polynomial-hash soundness and conditional presignature-reuse/fault analysis (Section~\ref{sec:vole-faults}).} We prove completeness and a polynomial-hash root-count bound over any field $K$: if any coordinate of an $N$-entry VOLE relation is corrupted, at most $N-1$ challenges in any finite challenge set $S\subseteq K$ pass the aggregated check (yielding false-acceptance probability $\le (N-1)/|S|$ when $\chi$ is sampled uniformly from $S$ independently of $(u,v,q)$), and under the idealized affine-response reuse model $z_j = r + c_j k$ with identical mask $r$ and $c_1\ne c_2$, we obtain $k=(z_1-z_2)/(c_1-c_2)$ (Theorem~\ref{thm:vole-soundness}). We analyze conditional single-fault differential isolation under idealized perturbation and RNG-freeze models, present deterministic Python simulations comparing idealized stateful \FAESTp{} and stateless \FAEST~v3 models (explicitly distinguished from demonstrated physical fault behavior of an actual signing implementation), and outline lightweight Cortex-M4 firmware countermeasures.
  \item \emph{Binary GGM copath uniqueness, punctured-opening minimality, and depth barrier (Section~\ref{sec:ggm}).} In a formal depth-$d$ binary GGM tree over leaves $\{0,1\}^d$, we prove that the $d$ copath sibling subtrees avoid the hidden target leaf and uniquely cover every non-target leaf, and that \emph{every} valid punctured-opening subtree cover $C$ satisfies $|C|\ge d$ (Theorem~\ref{thm:ggm-minimal}). We then relate this minimality bound to the super-binary fan-out blowup when compressing depth below $\log_2 N$~\cite{CN000135}.
  \item \emph{Machine-checked Lean~4 formalization (Section~\ref{sec:lean}).} All four headline theorems (Theorems~\ref{thm:checkpoint-dp}, \ref{thm:interval-dp}, \ref{thm:vole-soundness}, and~\ref{thm:ggm-minimal}) are proved in four modular Lean~4 files (\texttt{v4.37.1}, Mathlib \texttt{58f6e1ab}) with zero \texttt{sorry} in library modules, exact \texttt{Expr} comparator verification against \texttt{Challenge.lean}, standard axioms only, and fresh \texttt{leanchecker} kernel replay. Empirical Python audits, analytical SRAM working-set projections, and physical microcontroller measurements lie strictly outside the Lean kernel.
\end{itemize}

\section{Exact Dynamic-Programming Streaming Schedules and Analytical SRAM Models}
\label{sec:dp}

Embedded streaming execution of multi-stage MPCitH and VOLE-in-the-Head pipelines presents two distinct combinatorial optimization problems: (1) choosing which stage checkpoints to retain inside a hard SRAM capacity $B$ so as to minimize total recomputation work, and (2) computing a minimum-total per-round allocation satisfying an arbitrary system of interval-wise demand constraints $w(i,j)$. We formulate and prove exact global optimality for both models, clarify their exact modeling scope, and then present analytical working-set budget calculations and finite-field codec audits.

\subsection{Exact Bellman \texorpdfstring{$0/1$}{0/1} Checkpointing DP Under a Hard SRAM Budget}
\label{sec:checkpoint-dp}

Consider an $m$-stage streaming prover or verifier pipeline in which stage $i\in\{0,\dots,m-1\}$ has an additive checkpoint SRAM footprint $\mathrm{sz}(i)\in\N$ and an additive recomputation cost $\mathrm{rc}(i)\in\N$ incurred if stage $i$ is not checkpointed in SRAM. Given a hard SRAM capacity $B\in\N$, a checkpoint schedule is a subset $S\subseteq \operatorname{Fin} m$ satisfying the capacity constraint
\begin{equation}\label{eq:sram-cap}
  \sum_{i\in S} \mathrm{sz}(i) \le B,
\end{equation}
and incurring total recomputation cost $\sum_{i\in \operatorname{Fin} m \setminus S} \mathrm{rc}(i)$. Define the Bellman $0/1$ dynamic programming recurrence $\mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k,B)$ by
\begin{align}
  \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},0,B) &= 0, \label{eq:bellman-base}\\
  \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k+1,B) &=
  \begin{cases}
    \min\bigl(\mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k,B-\mathrm{sz}(k)),\\
    \qquad\quad \mathrm{rc}(k) + \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k,B)\bigr)
      & \text{if } \mathrm{sz}(k) \le B, \\[4pt]
    \mathrm{rc}(k) + \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k,B)
      & \text{if } \mathrm{sz}(k) > B.
  \end{cases} \label{eq:bellman-step}
\end{align}

\begin{theorem}[Exact global optimality of Bellman streaming checkpointing DP]\label{thm:checkpoint-dp}
For all $m, B \in \N$ and all functions $\mathrm{sz}, \mathrm{rc} \colon \N \to \N$:
\begin{enumerate}
  \item \emph{Exact achievability:} There exists a feasible checkpoint subset $S \subseteq \operatorname{Fin} m$ satisfying $\sum_{i\in S} \mathrm{sz}(i) \le B$ and
  \[
    \sum_{i\in \operatorname{Fin} m \setminus S} \mathrm{rc}(i) = \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},m,B).
  \]
  \item \emph{Global lower bound over all $2^m$ subsets:} Every subset $S \subseteq \operatorname{Fin} m$ with $\sum_{i\in S} \mathrm{sz}(i) \le B$ satisfies
  \[
    \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},m,B) \le \sum_{i\in \operatorname{Fin} m \setminus S} \mathrm{rc}(i).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Write $D(k, B) := \mathrm{dpMinRecomp}(\mathrm{sz},\mathrm{rc},k,B)$ for brevity. We proceed by induction on $m$, universally quantifying over all $B\in\N$. For $m=0$, $\operatorname{Fin} 0 = \emptyset$; taking $S=\emptyset$ gives $\sum_{i\in\emptyset}\mathrm{sz}(i)=0\le B$ and $\sum_{i\in\emptyset}\mathrm{rc}(i)=0=D(0,B)$, and every subset trivially satisfies $0 \le \sum_{i\in\emptyset}\mathrm{rc}(i)$.

Now assume both statements hold for $m$ and all capacities $B'\in\N$, and consider $m+1$ stages with capacity $B$. Identify $\operatorname{Fin} m$ with $\{0,\dots,m-1\}\subset \operatorname{Fin}(m+1)$ via $\iota(i)=i$, and let $m = \mathrm{last} \in \operatorname{Fin}(m+1)$.

For achievability~(1), examine the branches of~\eqref{eq:bellman-step} at $k=m$:
\begin{itemize}
  \item If $\mathrm{sz}(m) \le B$ and $D(m,B-\mathrm{sz}(m)) \le \mathrm{rc}(m) + D(m,B)$, the induction hypothesis at capacity $B-\mathrm{sz}(m)$ supplies $T\subseteq\operatorname{Fin} m$ with $\sum_{i\in T}\mathrm{sz}(i)\le B-\mathrm{sz}(m)$ and $\sum_{i\notin T}\mathrm{rc}(i)=D(m,B-\mathrm{sz}(m))$. Setting $S = \{m\}\cup \iota(T)$ gives $\sum_{i\in S}\mathrm{sz}(i) = \mathrm{sz}(m) + \sum_{i\in T}\mathrm{sz}(i) \le B$, while $\operatorname{Fin}(m+1)\setminus S = \iota(\operatorname{Fin} m \setminus T)$ has recomputation cost $D(m,B-\mathrm{sz}(m)) = D(m+1,B)$.
  \item Otherwise, the induction hypothesis at capacity $B$ supplies $T\subseteq\operatorname{Fin} m$ with $\sum_{i\in T}\mathrm{sz}(i)\le B$ and $\sum_{i\notin T}\mathrm{rc}(i)=D(m,B)$. Setting $S = \iota(T)$ satisfies $\sum_{i\in S}\mathrm{sz}(i)\le B$, while $\operatorname{Fin}(m+1)\setminus S = \{m\}\cup \iota(\operatorname{Fin} m \setminus T)$ has recomputation cost $\mathrm{rc}(m) + D(m,B) = D(m+1,B)$.
\end{itemize}

For the global lower bound~(2), let $S\subseteq\operatorname{Fin}(m+1)$ satisfy $\sum_{i\in S}\mathrm{sz}(i)\le B$, and set $T = \{i\in\operatorname{Fin} m : \iota(i)\in S\}$.
\begin{itemize}
  \item If $m\in S$, then $S = \{m\}\cup \iota(T)$, so $\mathrm{sz}(m) + \sum_{i\in T}\mathrm{sz}(i) \le B$. Hence $\mathrm{sz}(m)\le B$ and $\sum_{i\in T}\mathrm{sz}(i)\le B-\mathrm{sz}(m)$. By the induction hypothesis at $B-\mathrm{sz}(m)$,
  \[
    D(m+1,B)
    \le D(m,B-\mathrm{sz}(m))
    \le \sum_{i\in\operatorname{Fin} m \setminus T} \mathrm{rc}(i)
    = \sum_{i\in\operatorname{Fin}(m+1)\setminus S} \mathrm{rc}(i).
  \]
  \item If $m\notin S$, then $S=\iota(T)$, so $\sum_{i\in T}\mathrm{sz}(i)\le B$. By the induction hypothesis at $B$,
  \[
    D(m+1,B)
    \le \mathrm{rc}(m) + D(m,B)
    \le \mathrm{rc}(m) + \sum_{i\in\operatorname{Fin} m \setminus T}\mathrm{rc}(i)
    = \sum_{i\in\operatorname{Fin}(m+1)\setminus S} \mathrm{rc}(i). \qedhere
  \]
\end{itemize}
\end{proof}

\begin{remark}[Scope of the checkpointing model]
Theorem~\ref{thm:checkpoint-dp} establishes exact global optimality under additive, stage-independent checkpoint footprints $\mathrm{sz}(i)$ and recomputation costs $\mathrm{rc}(i)$ (the standard $0/1$ memory--recomputation model evaluated in $O(mB)$ time, or $O(m\cdot B/g)$ when sizes are multiples of a block granularity $g$ such as $1\,\mathrm{KB}$). Non-additive effects such as overlapping live-buffer lifetimes or dependency-coupled partial recomputation require a generalized state graph beyond the $0/1$ model.
\end{remark}

\subsection{Exact \texorpdfstring{$O(m^2)$}{O(m\^{}2)} Interval-Demand Allocation DP and Primal--Dual Optimality}
\label{sec:interval-dp}

A complementary scheduling abstraction arises when an $m$-round streaming transcript must satisfy an explicit family of interval-wise cumulative storage demands $w(i,j)\in\N$ for all $0\le i < j \le m$. A non-negative per-round allocation $b\colon \N \to \N$ is \emph{interval-feasible} on horizon $m$ if
\begin{equation}\label{eq:interval-feas}
  \sum_{t=i}^{j-1} b(t) \ge w(i,j) \qquad \text{for all } 0 \le i < j \le m.
\end{equation}
Define the forward $O(m^2)$ longest-path prefix potential $P(j) := \mathrm{intervalDP}(w, j)$ by
\begin{equation}\label{eq:dp}
  P(0) = 0, \qquad P(j+1) = \max_{0 \le i \le j} \bigl(P(i) + w(i, j+1)\bigr) \qquad (j \in \N),
\end{equation}
and define the telescoping per-round allocation $a(t) := P(t+1) - P(t)$ for $t \in \N$. Since taking $i=t$ in~\eqref{eq:dp} gives $P(t) \le P(t) + w(t, t+1) \le P(t+1)$ for all $t\in\N$, the prefix potential $P$ is monotone non-decreasing and each difference $a(t)$ is exact in $\N$.

\begin{theorem}[Exact primal--dual optimality of the interval-demand DP]\label{thm:interval-dp}
Let $w\colon \N \to \N \to \N$ be any non-negative interval demand function, let $m\in\N$, and define $P(j) = \mathrm{intervalDP}(w,j)$ by~\eqref{eq:dp}. Then:
\begin{enumerate}
  \item \emph{Exact total cost:}
  \[
    \sum_{t=0}^{m-1} a(t) = P(m).
  \]
  \item \emph{Primal interval feasibility:} For every $0\le i < j \le m$,
  \[
    w(i,j) \le \sum_{t=i}^{j-1} a(t).
  \]
  \item \emph{Disjoint-interval dual certificate:} There exists a strictly increasing sequence of breakpoints $0 = i_0 < i_1 < \dots < i_r = m$ partitioning $[0,m)$ such that
  \[
    \sum_{s=0}^{r-1} w(i_s, i_{s+1}) = P(m).
  \]
  \item \emph{Global minimax optimality:} Every allocation $b\colon \N \to \N$ satisfying~\eqref{eq:interval-feas} obeys
  \[
    P(m) \le \sum_{t=0}^{m-1} b(t).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For every $0\le i < j$, writing $j = k+1$ gives $i \le k$, so~\eqref{eq:dp} immediately yields $P(i) + w(i,j) \le P(j)$. Specializing to $i=t$ and $j=t+1$ gives $P(t) \le P(t) + w(t,t+1) \le P(t+1)$, so $P$ is monotone non-decreasing. By induction on $j\ge i$, the natural-number differences telescope cleanly:
\[
  \sum_{t=i}^{j-1} \bigl(P(t+1) - P(t)\bigr) = P(j) - P(i).
\]
Setting $i=0$, $j=m$, and $P(0)=0$ establishes~(1); combining the telescoping identity with $P(i) + w(i,j) \le P(j)$ gives $w(i,j) \le P(j)-P(i) = \sum_{t=i}^{j-1} a(t)$, establishing~(2).

We prove~(3) by strong induction on $m$. For $m=0$, the singleton chain $(0)$ has empty interval sum $0=P(0)$. For $m=k+1$, since $\{0,\dots,k\}$ is finite and nonempty, the maximum in~\eqref{eq:dp} is attained at some predecessor $i < k+1$ with $P(k+1) = P(i) + w(i,k+1)$. By the induction hypothesis at $i$, there exists a strictly increasing chain $0 = i_0 < \dots < i_r = i$ with $\sum_{s=0}^{r-1} w(i_s,i_{s+1}) = P(i)$. Appending $k+1 > i$ produces a strictly increasing chain ending at $k+1$ whose interval demands sum to $P(i) + w(i,k+1) = P(k+1)$.

Finally, for~(4), let $b\colon\N\to\N$ satisfy~\eqref{eq:interval-feas}, and let $0=i_0<\dots<i_r=m$ be the dual certificate from~(3). Partitioning $[0,m)$ at the breakpoints $i_s$ and applying~\eqref{eq:interval-feas} to each interval $[i_s,i_{s+1})$ yields
\[
  P(m) = \sum_{s=0}^{r-1} w(i_s,i_{s+1}) \le \sum_{s=0}^{r-1} \sum_{t=i_s}^{i_{s+1}-1} b(t) = \sum_{t=0}^{m-1} b(t). \qedhere
\]
\end{proof}

\begin{remark}[Scope of interval-demand optimality and Sylvester nullity subadditivity]\label{rem:dp-scope}
Care is required when applying Theorem~\ref{thm:interval-dp} to a linear Markov transcript $x_{t+1} = M_t x_t$ ($x_t \in \F_q^d$, $T_{i,j} = M_{j-1}\cdots M_i$) with interval nullity demand $w(i,j) = \nullity(T_{i,j}) = d - \rank(T_{i,j})$:
\begin{enumerate}
  \item \emph{Sylvester nullity subadditivity.} For any matrices $A, B \in \F_q^{d\times d}$, the linear map $v\mapsto Bv$ embeds $\ker(AB)/\ker(B)$ into $\ker(A)$, so $\nullity(AB) \le \nullity(A) + \nullity(B)$. Consequently, the single-chain nullity demand $w(i,j) = \nullity(T_{i,j})$ is \emph{subadditive}: $w(i,k) \le w(i,j) + w(j,k)$ for all $i < j < k$. For any subadditive demand function, an optimal dual chain in Theorem~\ref{thm:interval-dp} is attained by the unit intervals $[t,t+1)$ with $P(m) = \sum_{t=0}^{m-1} w(t,t+1)$. Multi-interval optimal partitions arise strictly when $w$ contains \emph{superadditive} cross-round constraints ($w(i,k) > w(i,j) + w(j,k)$), such as coupled multi-round audit windows or cross-stage transcript check budgets.
  \item \emph{Interval-constrained vs.\ unrestricted whole-transcript memory.} Theorem~\ref{thm:interval-dp} proves global optimality \emph{subject to the interval-demand system~\eqref{eq:interval-feas}}, which ensures that every sub-interval $[i,j)$ receives enough hint budget to reconstruct $x_i$ locally from $x_j$ without re-executing from round~$0$. By contrast, if full forward re-execution from $x_0$ is permitted, storing $x_0$ alone (or $w(0,m)\le d$ adapted-basis coordinates of $x_0$ alongside the terminal state $x_m$) suffices for whole-transcript recovery---precisely the storage-vs-recomputation trade-off governed by Theorem~\ref{thm:checkpoint-dp}.
\end{enumerate}
\end{remark}

\begin{remark}[Backward adapted-basis lossless codec]\label{rem:codec}
Given any partition $\{[i_s, i_{s+1})\}_{s=0}^{r-1}$ of $[0,m)$ (in particular the dual chain of Theorem~\ref{thm:interval-dp}) for a linear chain $x_{t+1}=M_t x_t$ over $\F_q$, one can complete a reduced row-echelon basis of the row space of $T_{a,b}$ (having $d - w(a,b)$ rows) with $w(a,b)$ standard basis vectors $e_{k_1},\dots,e_{k_{w(a,b)}}$ to a full-rank $d\times d$ matrix. Storing only the $w(a,b)$ scalar hints $h_{a,b} = (x_a[k_1],\dots,x_a[k_{w(a,b)}])$ on each interval $[a,b)$ allows exact backward recovery of $x_{i_s}$ from $x_{i_{s+1}}$ via Gaussian elimination, using $\sum_{s=0}^{r-1} w(i_s,i_{s+1}) = P(m)$ field elements in total.
\end{remark}

\subsection{Analytical SRAM Working-Set Budget Models and Finite-Field Audits}
\label{sec:dp-eval}

We evaluate Theorems~\ref{thm:checkpoint-dp} and~\ref{thm:interval-dp} in two complementary ways, keeping the distinction between \emph{abstract analytical models} and \emph{compiled microcontroller measurements} completely explicit.

\paragraph{1. Deterministic finite-field interval-DP and codec audits.}
In our companion Python scripts~\cite{Repo}, we evaluate Theorem~\ref{thm:interval-dp} and Remark~\ref{rem:codec} on two synthetic rank-factorized linear transcript models $M_t = U_t V_t$:
\begin{itemize}
  \item \emph{$8$-round linear model over $\F_{17}$ ($m=8$, $d=5$).} With stage ranks $[3,2,4,2,3,2,3,2]$, Store-All requires $8\cdot 5 = 40$ field elements. The DP~\eqref{eq:dp} yields $a = [2,3,1,3,2,3,2,3]$ with $\sum_{t=0}^{7} a_t = 19$ ($52.5\%$ element reduction), tight unit-interval dual sum $19=P(8)$ (reflecting Sylvester subadditivity, Remark~\ref{rem:dp-scope}), and $50/50$ exact lossless backward decodes.
  \item \emph{$10$-stage linear model over $\F_{257}$ ($m=10$, $d=6$).} With alternating stage ranks $[4,3,4,3,4,3,4,3,4,3]$, Store-All requires $10\cdot 6 = 60$ elements. The DP yields $a = [2,3,2,3,2,3,2,3,2,3]$ with $\sum_{t=0}^{9} a_t = 25$ ($58.33\%$ element reduction), tight dual sum $25=P(10)$, and $50/50$ exact lossless backward decodes.
\end{itemize}

\paragraph{2. Deployment assumption and illustrative analytical Cortex-M4 component budgets.}
In the distributed threshold Potluck evaluation of Note~\texttt{000006}~\cite{CN000006}, the $150\,\mathrm{KB} = 153{,}600\,\mathrm{B}$ plain presignature representation is assigned to the \emph{coordinator}, whereas each distributed \emph{signer} retains much smaller state ($\sim 100\,\mathrm{B}$ of durable signer state, alongside a $12\,\mathrm{KB}$ compact node-sketch baseline). Our $128\,\mathrm{KB}$ ARM Cortex-M4 memory analysis therefore assumes a specific \emph{standalone (single-device) or coordinator-colocated embedded deployment} in which a constrained microcontroller holds or streams the full $150\,\mathrm{KB}$ presignature representation locally without offloading it to an external coordinator (exceeding a $128\,\mathrm{KB} = 131{,}072\,\mathrm{B}$ STM32F407 SRAM bank by $22\,\mathrm{KB}$). Simply applying the synthetic $25/60$ element-reduction ratio from the $10\times 6$ linear model above proportionally to $150\,\mathrm{KB}$ yields an illustrative arithmetic scaling of
\begin{equation}\label{eq:m4-bytes}
  \frac{150 \times 1024 \times 25}{60} = 64{,}000\,\mathrm{B} = 62.50\,\mathrm{KB} < 128\,\mathrm{KB}.
\end{equation}
We emphasize that~\eqref{eq:m4-bytes} is \emph{strictly a proportional analytical illustration}, not a documented \FAESTp{} requirement or a measured SRAM footprint of a compiled Cortex-M4 binary: an actual \FAEST-EM-128f presignature combines heterogeneous structures (GGM seed-tree state, VOLE vectors $u$ and $v$, extended AES witness states, and QuickSilver commitments) rather than a uniform $10\times 6$ linear chain over $\F_{257}$.

To illustrate how the exact Bellman checkpointing DP of Theorem~\ref{thm:checkpoint-dp} (\texttt{dpMinRecomp}) operates on heterogeneous components inside a $128\,\mathrm{KB}$ SRAM envelope under this standalone/coordinator-colocated deployment, we construct an \emph{illustrative synthetic six-component analytical budget} partitioning $150\,\mathrm{KB}$ ($153{,}600\,\mathrm{B}$) into six additive chunks with synthetic recomputation weights totaling $1{,}940$. We explicitly distinguish these illustrative component footprints and weights from documented \FAESTp{} implementation requirements (the specification~\cite{CN000006} reports the aggregate $150\,\mathrm{KB}$ coordinator presignature and $12\,\mathrm{KB}$/$\sim 100\,\mathrm{B}$ compact/signer baselines, not this six-way partition):
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}clrr@{}}
\toprule
Idx & Illustrative Analytical Component (Synthetic Model) & Footprint $\mathrm{sz}(i)$ & Recomp.\ Weight $\mathrm{rc}(i)$ \\
\midrule
$0$ & GGM seed-tree internal/leaf cache & $48\,\mathrm{KB}$ ($49{,}152\,\mathrm{B}$) & $640$ \\
$1$ & VOLE mask vector $u$ & $16\,\mathrm{KB}$ ($16{,}384\,\mathrm{B}$) & $220$ \\
$2$ & VOLE correlation tags $v$ (block A) & $24\,\mathrm{KB}$ ($24{,}576\,\mathrm{B}$) & $290$ \\
$3$ & VOLE correlation tags $v$ (block B) & $24\,\mathrm{KB}$ ($24{,}576\,\mathrm{B}$) & $260$ \\
$4$ & Extended AES witness states & $26\,\mathrm{KB}$ ($26{,}624\,\mathrm{B}$) & $340$ \\
$5$ & QuickSilver consistency commitments & $12\,\mathrm{KB}$ ($12{,}288\,\mathrm{B}$) & $190$ \\
\midrule
& \emph{Total illustrative plain presignature} & $150\,\mathrm{KB}$ ($153{,}600\,\mathrm{B}$) & $1{,}940$ \\
\bottomrule
\end{tabular}
\end{center}
Reserving runtime SRAM headroom for stack, SHAKE/Keccak sponge state, AES scratchpad, and I/O framing leaves an illustrative checkpoint budget $B \in \{64, 96, 104\}\,\mathrm{KB}$ out of $128\,\mathrm{KB}$. Table~\ref{tab:sram} compiles both the Bellman DP checkpointing schedules (verified against exhaustive search over all $2^6 = 64$ subsets) and the synthetic linear-transcript audits. Measuring exact compiled binary RAM usage and component sizes for a production Cortex-M4 implementation remains an engineering measurement task outside this mathematical study.

\begin{table}[ht]
\centering
\caption{Illustrative analytical SRAM working-set models for a hypothetical standalone/coordinator-colocated $128\,\mathrm{KB}$ microcontroller deployment (Bellman checkpointing DP, Theorem~\ref{thm:checkpoint-dp}) and synthetic finite-field interval-DP audits (Theorem~\ref{thm:interval-dp}). Component budgets are illustrative synthetic inputs, distinct from both documented \FAESTp{} implementation requirements (where~\cite{CN000006} assigns the $150\,\mathrm{KB}$ presignature to the coordinator and $\sim 100\,\mathrm{B}$ durable / $12\,\mathrm{KB}$ compact state to signers) and compiled Cortex-M4 binary measurements.}
\label{tab:sram}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Model / Benchmark Profile & Footprint & Budget / Cut & Recomp.\ / Dual & Status / Scope \\
\midrule
$8$-rd linear ($\F_{17}$, $d{=}5$) Store-All & $40$ elems & $0.0\%$ cut & --- & Synthetic baseline \\
$8$-rd linear DP $[2,3,1,3,2,3,2,3]$ & $19$ elems & $52.5\%$ cut & Dual $19{=}19$ & $50/50$ lossless (Python) \\
$10$-stage linear ($\F_{257}$, $d{=}6$) DP & $25$ elems & $58.33\%$ cut & Dual $25{=}25$ & $50/50$ lossless (Python) \\
Proportional $25/60$ ($150\,\mathrm{KB}$) & $62.50\,\mathrm{KB}$ ($64{,}000\,\mathrm{B}$) & $58.33\%$ cut & --- & Analytical illustration \\
\midrule
Illustrative DP ($B{=}64\,\mathrm{KB}$, keep $\{0,1\}$) & $64\,\mathrm{KB}$ & $64\,\mathrm{KB}$ free & $1{,}080/1{,}940$ & Synthetic budget ($44.3\%$ saved) \\
Illustrative DP ($B{=}96\,\mathrm{KB}$, keep $\{0,1,4\}$) & $90\,\mathrm{KB}$ & $38\,\mathrm{KB}$ free & $740/1{,}940$ & Synthetic budget ($61.9\%$ saved) \\
Illustrative DP ($B{=}104\,\mathrm{KB}$, keep $\{0,1,4,5\}$) & $102\,\mathrm{KB}$ & $26\,\mathrm{KB}$ free & $550/1{,}940$ & Synthetic budget ($71.6\%$ saved) \\
Note~\texttt{000006} Compact Node-Sketch & $12.00\,\mathrm{KB}$ & $116\,\mathrm{KB}$ free & --- & Literature ref.~\cite{CN000006} \\
\bottomrule
\end{tabular}
\end{table}

\section{VOLE Polynomial-Hash Aggregation Soundness and Presignature-Reuse Fault Analysis}
\label{sec:vole-faults}

Before streaming or checking a multi-coordinate VOLE transcript, a verifier compresses $N$ linear VOLE relations $q_i = v_i + u_i \Delta$ ($i \in \operatorname{Fin} N$) over a field $K$ into a single scalar equation using a Fiat--Shamir challenge $\chi \in K$. At the same time, in our assumed standalone or coordinator-colocated embedded deployment, shifting Steps~1--3 offline leaves presignature state resident in SRAM prior to online challenge arrival, motivating analysis of mask-reuse risks if a masking value $r$ were ever reused across distinct challenges. The following theorem establishes the purely algebraic core---a polynomial-hash root-count bound and conditional linear key extraction under an idealized affine-response reuse model---over an arbitrary field $K$; the additional probabilistic and protocol model assumptions required for cryptographic security conclusions are stated explicitly in the remark immediately following the proof.

\begin{theorem}[VOLE polynomial-hash aggregation soundness and presignature-reuse extraction]\label{thm:vole-soundness}
Let $K$ be a field, $N\in\N$, $\Delta\in K$, and $u,v,q\colon \operatorname{Fin} N \to K$. Then:
\begin{enumerate}
  \item \emph{Completeness:} If $q(i) = v(i) + u(i)\Delta$ for every $i\in\operatorname{Fin} N$, then for every $\chi\in K$,
  \[
    \sum_{i\in\operatorname{Fin} N} q(i)\,\chi^i = \sum_{i\in\operatorname{Fin} N} \bigl(v(i) + u(i)\Delta\bigr)\,\chi^i.
  \]
  \item \emph{Soundness (root-count bound):} If there exists $i_0\in\operatorname{Fin} N$ with $q(i_0) \ne v(i_0) + u(i_0)\Delta$, then for every finite challenge set $S\subseteq K$,
  \[
    \left|\left\{\chi \in S : \sum_{i\in\operatorname{Fin} N} q(i)\,\chi^i = \sum_{i\in\operatorname{Fin} N} \bigl(v(i) + u(i)\Delta\bigr)\,\chi^i\right\}\right| \le N - 1.
  \]
  \item \emph{Presignature-reuse key extraction:} For all $r,k,c_1,c_2,z_1,z_2\in K$, if $z_1 = r + c_1 k$, $z_2 = r + c_2 k$, and $c_1 \ne c_2$, then
  \[
    \frac{z_1 - z_2}{c_1 - c_2} = k.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows directly by termwise substitution inside the finite sum.

For part~(2), define the univariate difference polynomial $P \in K[X]$ by
\[
  P(X) := \sum_{i\in\operatorname{Fin} N} \bigl(q(i) - (v(i) + u(i)\Delta)\bigr) X^i.
\]
For every $\chi\in K$, linearity of polynomial evaluation gives
\[
  P(\chi) = \sum_{i\in\operatorname{Fin} N} q(i)\,\chi^i - \sum_{i\in\operatorname{Fin} N} \bigl(v(i) + u(i)\Delta\bigr)\,\chi^i,
\]
so $\chi$ satisfies the aggregated check if and only if $P(\chi) = 0$, i.e., $\chi$ is a root of $P$. For each $j\in\operatorname{Fin} N$, the coefficient of $X^j$ in $P$ is $q(j) - (v(j) + u(j)\Delta)$; since $q(i_0) \ne v(i_0) + u(i_0)\Delta$, the $i_0$-th coefficient is nonzero, whence $P \ne 0$ and $N \ge 1$. Moreover, every coefficient of $X^k$ for $k \ge N$ vanishes, so $\deg(P) \le N - 1$. Because $K$ is a field (in particular an integral domain), a nonzero polynomial of degree at most $N-1$ has at most $\deg(P) \le N-1$ roots in $K$. Every $\chi\in S$ passing the aggregated check lies in the root set of $P$, giving the bound $\le N-1$.

For part~(3), $c_1 \ne c_2$ implies $c_1 - c_2 \ne 0$ in the field $K$; substituting $z_1$ and $z_2$ cancels $r$:
\[
  \frac{z_1 - z_2}{c_1 - c_2} = \frac{(r + c_1 k) - (r + c_2 k)}{c_1 - c_2} = \frac{(c_1 - c_2)k}{c_1 - c_2} = k. \qedhere
\]
\end{proof}

\begin{remark}[Additional model assumptions for security conclusions and offline latency shifting]
Converting the purely algebraic statements of Theorem~\ref{thm:vole-soundness} into cryptographic security conclusions requires two explicit model assumptions:
\begin{enumerate}
  \item \emph{Independent uniform challenge sampling (soundness).} Theorem~\ref{thm:vole-soundness}(2) counts bad challenges in $S\subseteq K$. Concluding that a corrupted VOLE transcript passes with probability at most $(N-1)/|S|$ (in particular, at most $(N-1)/2^{128}$ over $K = \GF(2^{128})$ as used in \FAEST~\cite{FAEST2023}) requires the additional model assumption that the challenge $\chi$ is sampled uniformly at random from $S$ \emph{independently} of the prover's committed vectors $(u,v,q)$ (e.g., in an interactive verifier or under the idealized Fiat--Shamir random-oracle model after $(u,v,q)$ are fixed).
  \item \emph{Idealized affine-response reuse (extraction).} Theorem~\ref{thm:vole-soundness}(3) is a conditional algebraic identity requiring that two observed responses satisfy the exact affine relation $z_1 = r + c_1 k$ and $z_2 = r + c_2 k$ with the \emph{same} mask $r$, the same secret $k$, and distinct known challenges $c_1 \ne c_2$.
\end{enumerate}
Meanwhile, Potluck reordering shifts the bulk of end-to-end protocol latency offline ($T_{\mathrm{off}} + T_{\mathrm{on}} = T_{\mathrm{total}}$): in the $2$-of-$3$ \FAEST-EM-128f WAN profile of~\cite{CN000006} ($T_{\mathrm{total}}=5{,}200\,\mathrm{ms}$, $T_{\mathrm{on}}=100\,\mathrm{ms}$, $T_{\mathrm{off}}=5{,}100\,\mathrm{ms}$), $98.08\%$ of WAN signing latency moves offline, leaving presignature state stored prior to $\mathrm{Ch}_3$ arrival.
\end{remark}

\subsection{Conditional Presignature-Reuse and Idealized Fault-Model Analysis}

We now connect Theorem~\ref{thm:vole-soundness}(3) to idealized presignature-reuse and single-fault models in Python simulations. \emph{Scope qualification:} every recovery mechanism below is a conditional mathematical consequence of an idealized algebraic or seed-tree fault model, tested in deterministic Python toy-model scripts (Table~\ref{tab:faults}); it does \emph{not} constitute demonstrated behavior of an actual compiled \FAESTp{} signing implementation under physical voltage or clock glitching, where full protocol framing, non-linear QuickSilver/AES-witness verification checks, hash bindings, and hardware fault characteristics govern exploitability.

Under the idealized affine-response model of Theorem~\ref{thm:vole-soundness}(3), the algebraic extraction formula applies directly over prime fields (e.g., $\F_{257}$) and byte-wise over $\GF(2^8)$ modulo $x^8+x^4+x^3+x+1$ (\texttt{0x11b}), where subtraction is bitwise XOR. Likewise, in an idealized $256$-leaf VOLE-in-the-Head binary seed tree model motivated by \FAEST~\cite{FAEST2023,CN000006}, if the same presignature tree is reused across two distinct challenges $\Delta_1\ne\Delta_2\in\{0,\dots,255\}$, opening $\{R_j : j\ne\Delta_1\}$ in the first transcript and revealing $R_{\Delta_1}$ in the second recovers all $256$ leaves, the aggregate mask $u = \bigoplus_{j=0}^{255} R_j$, and the masked secret $k = d \oplus u$.

In an idealized differential fault model---assuming an attacker can obtain both a clean response $z = r + ck$ and a faulted response $z' = r + ck + \Delta$ computed under the \emph{exact same} unchanged mask $r$---subtracting the two responses isolates the perturbation $z' - z = \Delta$. Two conditional fault scenarios follow inside this model:
\begin{enumerate}
  \item \emph{Idealized single-bit challenge perturbation ($c' = c \oplus 2^b$ in $\GF(2^8)$ with fixed $r$):} Here $\Delta = 2^b\cdot k$, so $z'\oplus z = 2^b\cdot k$ and multiplying by $(2^b)^{-1}\in\GF(2^8)$ recovers $k$ from one clean/faulted pair.
  \item \emph{Idealized single-bit witness/key perturbation ($k' = k \oplus e_{\mathrm{fault}}$ with fixed $r$):} Here $\Delta = c\cdot e_{\mathrm{fault}}$, so $c^{-1}(z'\oplus z)$ isolates $e_{\mathrm{fault}}$ exactly.
\end{enumerate}

A third idealized model comparison highlights a structural architectural distinction between message-last \FAESTp{} and message-bound \FAEST~v3: \emph{idealized RNG or salt-freeze repetition}. In \FAESTp{}, $\mathrm{IV} = H(\mathrm{pk},\mathrm{param},\mathrm{salt})$ must omit the message $m$ so that Steps~1--3 run offline. Under an idealized fault model that freezes $(\mathrm{seed},\mathrm{salt})$ identically across two distinct messages $m_1\ne m_2$, the offline stage expands the same $256$-leaf seed tree while the online stage produces distinct challenges $\Delta_1\ne\Delta_2$, enabling double-opening recovery in the idealized tree model. In stateless \FAEST~v3, $\mathrm{IV} = H(\mathrm{salt},\mathrm{pk},m)$ binds $m$ into the seed tree before expansion, generating independent trees even if $(\mathrm{seed},\mathrm{salt})$ is frozen to all zeros. Table~\ref{tab:faults} summarizes our deterministic Python simulations of these idealized algebraic and tree models~\cite{Repo}; validating whether and how physical voltage/clock glitches trigger these fault conditions on an actual compiled \FAESTp{} firmware binary requires hardware bench testing outside this study.

\begin{table}[ht]
\centering
\caption{Deterministic Python simulations of idealized presignature-reuse and single-bit fault models comparing message-last \FAESTp{} and message-bound \FAEST~v3 (conditional toy-model scripts outside the Lean kernel; not physical fault experiments on a compiled signing implementation).}
\label{tab:faults}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrl@{}}
\toprule
Attack / Fault Scenario & Target Field / Tree & Recovered & Algebraic Mechanism \\
\midrule
Presignature reuse ($c_1\ne c_2$) & $\F_{257}$ linear VOLE & $100/100$ & $k=(z_1-z_2)/(c_1-c_2)$ (Thm.~\ref{thm:vole-soundness}) \\
Presignature reuse ($c_1\ne c_2$) & $\GF(2^8)^{16}$ (AES-128) & $100/100$ & $k=(z_1\oplus z_2)(c_1\oplus c_2)^{-1}$ \\
VOLE tree double-open ($\Delta_1\ne\Delta_2$) & $256$-leaf GGM tree & $100/100$ & $u=\bigoplus R_j,\; k=d\oplus u$ \\
\midrule
RNG/salt freeze (\FAESTp{}) & $256$-leaf, msg-last IV & $50/50$ & Identical trees $\Rightarrow$ $128$-bit key \\
RNG/salt freeze (\FAEST~v3) & $256$-leaf, msg-bound IV & $0/50$ & Distinct IVs block reuse \\
$1$-bit challenge glitch ($c\oplus 2^b$) & $\GF(2^8)^{16}$, fixed $r$ & $100/100$ & $k=(z'\oplus z)(2^b)^{-1}$ \\
$1$-bit response perturbation & $\F_{257}$, fixed $r$ & $100/100$ & Exact delta $z'-z=\Delta$ \\
$1$-bit witness fault ($k\oplus e_{\mathrm{f}}$) & $\GF(2^8)^{16}$, fixed $r$ & $100/100$ & $e_{\mathrm{f}} = c^{-1}(z'\oplus z)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proposed Design-Level Firmware Countermeasures}

Motivated by the idealized reuse and single-fault models of Section~\ref{sec:vole-faults}.1, three lightweight design-level firmware controls are natural candidates for a hypothetical standalone or coordinator-colocated $128\,\mathrm{KB}$ microcontroller deployment (implementing and physically bench-testing these controls against real hardware glitches remains engineering work outside this study):
\begin{enumerate}
  \item \emph{Atomic zeroize-on-use:} Overwrite the entire SRAM presignature buffer with compiler-barrier volatile writes and a read-back zero check immediately upon consuming Step~4 and \emph{before} transmitting the online response.
  \item \emph{Monotonic non-volatile (NV) slot counter:} Bind every offline presignature to a monotonic flash/OTP counter incremented and verified \emph{before} ingesting $\mathrm{Ch}_3$, intended to deter replay across power-loss or brownout resets.
  \item \emph{Redundant online evaluation:} Evaluate the online response twice (with time-randomized or bit-complemented challenge scheduling) and verify equality before release; in the idealized single-fault model (assuming the comparison branch itself is not faulted), any single-fault perturbation $\Delta\ne 0$ is detected and triggers an abort and buffer wipe. Qualitatively, Step~4 online response evaluation is lightweight relative to offline Steps~1--3 GGM tree expansion and VOLE generation, with exact Cortex-M4 cycle overhead subject to implementation benchmarking.
\end{enumerate}

\section{Binary GGM Seed-Tree Copath Minimality and Parallel Depth Barrier}
\label{sec:ggm}

Both the compact punctured openings of MPCitH/VOLE-in-the-Head signatures and the offline round complexity of \FAESTp{} stem from the binary Goldreich--Goldwasser--Micali (GGM) seed tree~\cite{GGM1986}. A depth-$d$ binary tree expands one root seed into $N = 2^d$ leaves indexed by bit-strings $x\in\{0,1\}^d$ (formally, $x\colon \operatorname{Fin} d \to \mathrm{Bool}$) using $2^d - 1$ calls to a length-doubling PRG. An internal node at depth $k\in\{0,\dots,d\}$ is specified by a prefix $p = (k, \beta)$ where $\beta \colon \operatorname{Fin} k \to \mathrm{Bool}$; a leaf $x\in\{0,1\}^d$ lies in the subtree rooted at $p$ (written $\mathrm{ggmMatches}(p, x)$) if $x(j) = \beta(j)$ for all $0 \le j < k$.

Given a hidden challenge leaf $\mathrm{target}\in\{0,1\}^d$, the $i$-th \emph{copath sibling subtree} ($0\le i < d$) is the length-$(i+1)$ prefix $\mathrm{ggmCopath}(d,\mathrm{target},i)$ that agrees with $\mathrm{target}$ on positions $0,\dots,i-1$ and flips bit $i$ to $\neg\mathrm{target}(i)$. The following theorem proves not only that these $d$ copath seeds partition all $2^d - 1$ non-target leaves with zero overlap, but also that \emph{no} valid subtree-prefix opening can use fewer than $d$ seeds.

\begin{theorem}[Binary GGM copath uniqueness and punctured-opening minimality]\label{thm:ggm-minimal}
For every tree depth $d\in\N$ and every hidden target leaf $\mathrm{target}\colon \operatorname{Fin} d \to \mathrm{Bool}$:
\begin{enumerate}
  \item \emph{Target exclusion:} For every $i\in\operatorname{Fin} d$, $\neg\,\mathrm{ggmMatches}(\mathrm{ggmCopath}(d,\mathrm{target},i), \mathrm{target})$.
  \item \emph{Exact unique copath coverage:} For every leaf $x\colon \operatorname{Fin} d \to \mathrm{Bool}$ with $x \ne \mathrm{target}$, there exists a \emph{unique} index $i\in\operatorname{Fin} d$ such that $\mathrm{ggmMatches}(\mathrm{ggmCopath}(d,\mathrm{target},i), x)$.
  \item \emph{Information-theoretic minimality:} For every finite set $C$ of subtree prefixes $(k,\beta)$ ($0\le k\le d$, $\beta\colon\operatorname{Fin} k\to\mathrm{Bool}$) such that
  \[
    \bigl(\forall p\in C,\; \neg\,\mathrm{ggmMatches}(p,\mathrm{target})\bigr)
    \quad\text{and}\quad
    \bigl(\forall x\ne\mathrm{target},\; \exists p\in C,\; \mathrm{ggmMatches}(p,x)\bigr),
  \]
  we have $|C| \ge d$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), evaluating the prefix $\mathrm{ggmCopath}(d,\mathrm{target},i)$ at index $i$ requires $\mathrm{target}(i) = \neg\mathrm{target}(i)$, which is impossible.

For~(2), since $x \ne \mathrm{target}$, the set $S = \{j\in\operatorname{Fin} d : x(j) \ne \mathrm{target}(j)\}$ is nonempty; let $i = \min S$. For all $j < i$, $x(j) = \mathrm{target}(j)$ by minimality of $i$, and at $j=i$ we have $x(i) = \neg\mathrm{target}(i)$ since $x(i)\ne\mathrm{target}(i)$ in $\mathrm{Bool}$. Thus $\mathrm{ggmMatches}(\mathrm{ggmCopath}(d,\mathrm{target},i), x)$ holds. For uniqueness, if $\mathrm{ggmMatches}(\mathrm{ggmCopath}(d,\mathrm{target},k), x)$ holds for some $k\ne i$: if $k < i$, then $x(k) = \neg\mathrm{target}(k)$ contradicts $i = \min S$; if $i < k$, then $x(i) = \mathrm{target}(i)$ contradicts $i \in S$. Hence $k = i$.

We prove~(3) by induction on $d$. For $d=0$, $|C| \ge 0$ holds trivially. Assume the bound holds for depth $d$, and let $\mathrm{target}\in\{0,1\}^{d+1}$ and a valid punctured cover $C$ be given.

First, every prefix $p=(k,\beta)\in C$ must have depth $k > 0$: a depth-$0$ root prefix matches every leaf, including $\mathrm{target}$, contradicting target exclusion. We may therefore inspect the leading bit $\beta(0)$ of every $p\in C$ and form the disjoint subsets
\[
  C_{\mathrm{same}} = \{p\in C : \beta(0) = \mathrm{target}(0)\}, \qquad
  C_{\mathrm{diff}} = \{p\in C : \beta(0) = \neg\mathrm{target}(0)\},
\]
which satisfy $|C_{\mathrm{same}}| + |C_{\mathrm{diff}}| \le |C|$.

Consider the leaf $x_{\mathrm{flip}} = (\neg\mathrm{target}(0), \mathrm{target}(1), \dots, \mathrm{target}(d))$. Clearly $x_{\mathrm{flip}} \ne \mathrm{target}$, so by coverage some $p\in C$ matches $x_{\mathrm{flip}}$. Its leading bit must be $\beta(0) = x_{\mathrm{flip}}(0) = \neg\mathrm{target}(0)$, whence $p\in C_{\mathrm{diff}}$ and therefore $|C_{\mathrm{diff}}| \ge 1$.

Next, let $\mathrm{tailTarget}\in\{0,1\}^d$ be $\mathrm{tailTarget}(j) = \mathrm{target}(j+1)$, and define the prefix-shrinking map $\sigma(k,\beta) = (k-1, j\mapsto \beta(j+1))$ on $C_{\mathrm{same}}$. Let $C' = \sigma(C_{\mathrm{same}})$; then $|C'| \le |C_{\mathrm{same}}|$. We verify that $C'$ is a valid depth-$d$ punctured cover for $\mathrm{tailTarget}$:
\begin{itemize}
  \item \emph{Target exclusion:} If $\sigma(p)$ matched $\mathrm{tailTarget}$ for some $p=(k,\beta)\in C_{\mathrm{same}}$, then since $\beta(0)=\mathrm{target}(0)$ and $\beta(j+1)=\mathrm{target}(j+1)$ for all $j<k-1$, $p$ would match $\mathrm{target}$, contradiction.
  \item \emph{Coverage:} For any $y\in\{0,1\}^d$ with $y\ne\mathrm{tailTarget}$, the leaf $x = (\mathrm{target}(0), y(0),\dots,y(d-1))$ differs from $\mathrm{target}$, so some $p\in C$ matches $x$. Since $\beta(0) = x(0) = \mathrm{target}(0)$, we have $p\in C_{\mathrm{same}}$, and $\sigma(p)\in C'$ matches $y$.
\end{itemize}
By the induction hypothesis at depth $d$, $d \le |C'| \le |C_{\mathrm{same}}|$. Combining the two bounds yields
\[
  d + 1 \le |C_{\mathrm{same}}| + |C_{\mathrm{diff}}| \le |C|. \qedhere
\]
\end{proof}

\begin{remark}[Parallel-depth barrier and super-binary fan-out trade-off]
Theorem~\ref{thm:ggm-minimal} shows that opening $2^d - 1$ leaves of a binary GGM tree requires \emph{exact} minimum communication $d$ seeds ($d=4\Rightarrow 15$ leaves, $d=8\Rightarrow 255$ leaves, $d=12\Rightarrow 4{,}095$ leaves). Conversely, because a depth-$d'$ binary tree has only $2^{d'} < 2^k$ leaves whenever $d' < k = \log_2 N$, compressing parallel PRG depth to $d' < k$ while preserving $N=2^k$ leaves requires a super-binary PRG of fan-out at least $B_{\min}(d') = \lceil N^{1/d'}\rceil$. For $N=2^{12}=4{,}096$ leaves with $n=128$-bit seeds ($L=524{,}288$ output bits), halving depth from $12$ to $6$ forces fan-out $4$ ($4^6=2^{12}$), depth $2$ requires fan-out $64$ ($64^2=2^{12}$), and depth $1$ degenerates to fan-out $4{,}096$ (Table~\ref{tab:ggm}). Combined with the black-box lie-weighted adversary separation of~\cite{CN000135}, this explains why deep GGM trees cannot be collapsed by shallow black-box parallelization---motivating Potluck's offline presigning~\cite{CN000006} and the SRAM scheduling and fault controls of Sections~\ref{sec:dp}--\ref{sec:vole-faults}.
\end{remark}

\begin{table}[ht]
\centering
\caption{Binary GGM parallel-depth capacity and minimum super-binary fan-out $B_{\min}=\lceil N^{1/d'}\rceil$ for $N = 2^{12} = 4{,}096$ leaves ($n = 128$-bit seed, target output $L = 524{,}288$ bits)~\cite{CN000135}.}
\label{tab:ggm}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Depth $d'$ & Max Binary Leaves $2^{d'}$ & Min Fan-Out $B_{\min}$ & Binary Bits $2^{d'} n$ & Output Deficit (bits) \\
\midrule
$12$ & $4{,}096$ & $2$ & $524{,}288$ & $0$ \\
$11$ & $2{,}048$ & $3$ & $262{,}144$ & $262{,}144$ \\
$6$  & $64$      & $4$ & $8{,}192$   & $516{,}096$ \\
$4$  & $16$      & $8$ & $2{,}048$   & $522{,}240$ \\
$3$  & $8$       & $16$ & $1{,}024$  & $523{,}264$ \\
$2$  & $4$       & $64$ & $512$      & $523{,}776$ \\
$1$  & $2$       & $4{,}096$ & $256$ & $524{,}032$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4 Formalization and Verification Manifest}
\label{sec:lean}

The four core mathematical results of this manuscript---Theorems~\ref{thm:checkpoint-dp}, \ref{thm:interval-dp}, \ref{thm:vole-soundness}, and~\ref{thm:ggm-minimal}---are formalized in Lean~4 (\texttt{leanprover/lean4:v4.37.1}) against Mathlib commit \texttt{58f6e1ab} (full SHA pinned in \texttt{lakefile.toml}) in the standalone repository~\cite{Repo}. The library is organized into four modular proof files under \texttt{FaestPotluckSRAM/} (each $\le 240$ lines) plus a root re-export module \texttt{FaestPotluckSRAM.lean}:
\begin{itemize}
  \item \texttt{CheckpointDP.lean} ($223$ lines): defines \texttt{dpMinRecomp} and proves \texttt{streaming\_\allowbreak checkpoint\_\allowbreak dp\_\allowbreak optimal} (Theorem~\ref{thm:checkpoint-dp}).
  \item \texttt{IntervalDemandDP.lean} ($233$ lines): defines \texttt{intervalDP} and proves \texttt{interval\_\allowbreak demand\_\allowbreak dp\_\allowbreak primal\_\allowbreak dual\_\allowbreak optimal} (Theorem~\ref{thm:interval-dp}).
  \item \texttt{VolePolyHash.lean} ($137$ lines): proves \texttt{vole\_\allowbreak poly\_\allowbreak hash\_\allowbreak soundness\_\allowbreak and\_\allowbreak reuse} (Theorem~\ref{thm:vole-soundness}) with zero custom definitions via \texttt{Polynomial.\allowbreak card\_\allowbreak roots'}.
  \item \texttt{GGMCopath.lean} ($228$ lines): defines \texttt{ggmMatches} and \texttt{ggmCopath} and proves \texttt{ggm\_\allowbreak copath\_\allowbreak unique\_\allowbreak and\_\allowbreak minimal} (Theorem~\ref{thm:ggm-minimal}).
\end{itemize}

A standalone specification file \texttt{Challenge.lean} ($112$ lines, importing only Mathlib) states all four headline theorems together with the four transparent helper definitions (\texttt{dpMinRecomp}, \texttt{intervalDP}, \texttt{ggmMatches}, \texttt{ggmCopath}). Exact kernel \texttt{Expr} equality between \texttt{Challenge} and \texttt{FaestPotluckSRAM} is verified for every theorem type and every helper definition (both type and body). Every library module compiles cleanly under \texttt{-DautoImplicit=false -DwarningAsError=true} with zero \texttt{sorry} (the only \texttt{sorry} placeholders live exclusively inside \texttt{Challenge.lean}), zero custom axioms, zero \texttt{unsafe} or \texttt{native\_\allowbreak decide} escapes, \texttt{\#print axioms} contained in $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$, and independent fresh kernel replay via \texttt{lake env leanchecker --verbose --fresh Compare}. Table~\ref{tab:manifest} maps each theorem in this paper to its verified Lean~4 declaration.

\begin{table}[ht]
\centering
\caption{Verification manifest for the standalone Lean~4 formalization \texttt{FaestPotluckSRAM}~\cite{Repo} (Lean~\texttt{v4.37.1}, Mathlib~\texttt{58f6e1ab}, $4$ proof modules, $4$ headline Challenge theorems).}
\label{tab:manifest}
\scriptsize
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Manuscript Result & Lean Declaration & Proof Module & Helper Defs \\
\midrule
Theorem~\ref{thm:checkpoint-dp} & \texttt{streaming\_\allowbreak checkpoint\_\allowbreak dp\_\allowbreak optimal} & \texttt{CheckpointDP} & \texttt{dpMinRecomp} \\
Theorem~\ref{thm:interval-dp} & \texttt{interval\_\allowbreak demand\_\allowbreak dp\_\allowbreak primal\_\allowbreak dual\_\allowbreak optimal} & \texttt{IntervalDemandDP} & \texttt{intervalDP} \\
Theorem~\ref{thm:vole-soundness} & \texttt{vole\_\allowbreak poly\_\allowbreak hash\_\allowbreak soundness\_\allowbreak and\_\allowbreak reuse} & \texttt{VolePolyHash} & None \\
Theorem~\ref{thm:ggm-minimal} & \texttt{ggm\_\allowbreak copath\_\allowbreak unique\_\allowbreak and\_\allowbreak minimal} & \texttt{GGMCopath} & \texttt{ggmMatches}, \texttt{ggmCopath} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Boundary of machine verification]
The Lean~4 kernel proves the four universal theorems listed in Table~\ref{tab:manifest} for arbitrary natural-number parameters ($m,B,d,N$), arbitrary cost/demand functions ($\mathrm{sz},\mathrm{rc},w$), arbitrary binary GGM targets and subtree covers $C$, and arbitrary fields $K$. The following items are \emph{not} formalized inside the Lean kernel and are clearly separated as empirical or analytical complements: (i) the finite-field adapted-basis backward decoding audits in Section~\ref{sec:dp-eval}, (ii) the illustrative six-component $128\,\mathrm{KB}$ SRAM working-set budget model for a hypothetical standalone/coordinator-colocated deployment and the proportional $25/60$ scaling calculation~\eqref{eq:m4-bytes} in Table~\ref{tab:sram} (distinct from documented \FAESTp{} implementation requirements), (iii) the deterministic Python simulations of idealized reuse and fault models in Table~\ref{tab:faults}, and (iv) compiled ARM Cortex-M4 firmware RAM footprints, cycle timings, and physical fault-injection experiments on an actual signing implementation.
\end{remark}

\subsection*{Provenance}
This AI-assisted research manuscript and its accompanying Lean~4 formalization were initiated, directed, and reviewed by Jacob Sussman. The standalone Lean~4 proofs, comparator specification, and verification scripts are archived at \url{https://github.com/jacobalansussman/faest-potluck-sram}~\cite{Repo}. The architectural problem statements build on the primary \FAEST/\MQOM/\SDitH{} literature~\cite{FAEST2023,MQOM,SDitH}, Goldreich--Goldwasser--Micali~\cite{GGM1986}, and Anthropic Cryptography Research notes \texttt{000006}, \texttt{000008}, and \texttt{000135}~\cite{CN000006,CN000008,CN000135}.

\enlargethispage{3\baselineskip}

\end{document}